\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.12in,vmargin=1.05in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Global Glimm Problem, the Trace Problem and Factoriality of Tracial Ultrapowers},pdfauthor={Sayed Barez},
 pdfsubject={Continuous fields of CAR algebras and uniform tracial completions},
 pdfkeywords={Global Glimm Problem, traces, factoriality, W*-bundles, ultrapowers}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\B}{\mathcal B}
\newcommand{\M}{\mathcal M}
\newcommand{\T}{\mathcal T}
\newcommand{\II}{\mathrm{II}_1}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Prim}{Prim}
\DeclareMathOperator{\Prob}{Prob}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\dist}{dist}

\title{\LARGE The Global Glimm Problem, the Trace Problem\\[3pt]
and Factoriality of Tracial Ultrapowers}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a separable unital nuclear $C^*$-algebra over the Hilbert cube with every fiber isomorphic to the CAR algebra. It is nowhere scattered, yet every element is scalar in some fiber. This gives a negative answer to the Global Glimm Problem and to three embedding questions of Robert and R{\o}rdam. The uniform tracial completion is factorial of type $\mathrm{II}_1$, with all point fibers isomorphic to the hyperfinite factor. It admits a tracial state that is discontinuous on the unit ball for the uniform $2$-norm. For every free ultrafilter on the natural numbers, the designated traces on its uniform tracial ultrapower fail to form a face. Both phenomena arise from the same calculation of a top Stiefel--Whitney class, applied to off-diagonal matrix blocks of different relative sizes.
\end{abstract}

\section{Introduction}

Every fiber of the field constructed below contains a unital copy of $M_2$.
Nevertheless, for every section there is a fiber in which the section is scalar.
In particular, any square-zero section vanishes somewhere. We show that the
same obstruction to choosing matrices continuously also produces new traces
upon completion and destroys factoriality upon passage to an ultrapower.

Let $Q=[0,1]^{\N}$, let $D=\bigotimes_{j=1}^\infty M_2(\C)$ be the CAR algebra,
and let $R$ be the hyperfinite $\II$ factor with separable predual.
We use normalized traces throughout. For a unital $C^*$-algebra $A$ with
tracial state space $T(A)$, write
\[
           \|a\|_{2,u}=\sup_{\tau\in T(A)}\tau(a^*a)^{1/2}.
\]
The uniform tracial completion $\M$ is obtained by completing norm-bounded
balls for this seminorm. Write $\T$ for the canonical extensions of $T(A)$ to
$\M$. A tracially complete pair is \emph{factorial} if its designated traces
form a closed face of the full tracial state space
\cite[Definition~3.13]{CC}. Thus factoriality is a condition on a convex
set of traces, even for a bundle whose individual fibers are factors.

\begin{theorem}\label{thm:main}
For every integer $m\geq 1$ there is a separable unital nuclear continuous
$C(Q)$-algebra $A$ with the following properties.
\begin{enumerate}
\item Every fiber is isomorphic to $D$, and $\Prim(A)$ is homeomorphic to
$Q$. The algebra is nowhere scattered, and for each $a_1,\ldots,a_m\in A$
there is an $x\in Q$ with $a_i(x)\in\C 1$ for all $i$.
\item $T(A)$ is affinely homeomorphic to $\Prob(Q)$. The pair $(\M,\T)$ is
strictly separable, factorial and of type $\II$. Its continuous $W^*$-bundle
over $Q$ has every fiber isomorphic to $R$.
\item There is a tracial state $\alpha$ on $\M$ and a sequence of positive
contractions $H_N$ with
\[
                \|H_N\|_{2,u}\longrightarrow 0,\qquad
                \alpha(H_N)=1\quad\text{for every }N.
\]
\item For every free ultrafilter $\omega$ on $\N$, there are tracial states
$\alpha_\omega,\beta_\omega$ on the uniform tracial ultrapower $\M^\omega$
such that
\[
     \alpha_\omega,\beta_\omega\notin\T^\omega,\qquad
     \tfrac12(\alpha_\omega+\beta_\omega)\in\T^\omega,
\]
where $\T^\omega$ is the weak$^*$-closed convex hull of the limit traces
from $\T$.
\end{enumerate}
\end{theorem}

The case $m=1$ suffices for all the questions below. Increasing $m$ gives
examples in which even $m$ quasinilpotents together cannot generate the
whole algebra as a closed two-sided ideal. The bound is sharp
(Remark~\ref{rem:sharp}).

\subsection{The questions}
An element is \emph{full} if the closed two-sided ideal it generates is the
whole algebra. A $C^*$-algebra is \emph{nowhere scattered} if no quotient has
a nonzero elementary ideal \cite[Theorem~3.1]{NS}. The Global Glimm Problem
asks whether every nowhere scattered algebra has the Global Glimm Property
\cite{GG}. At the unit of a unital algebra this property requires a full
square-zero element. Theorem~\ref{thm:main} gives a negative answer even for
nuclear algebras. It also answers Problem~LXXIII of
Schafhauser, Tikuisis and White \cite{STW}. The infinite covering dimension
of the primitive ideal space distinguishes the example from the
finite-dimensional Hausdorff case discussed there and from the result for
topological dimension zero of Ng, Thiel and Vilalta \cite{NTV}.

Robert and R{\o}rdam \cite[pp.~1--2]{RR} asked three questions about unital
algebras without nonzero finite-dimensional representations. In the algebra
of Theorem~\ref{thm:main} there is no embedding of a unital simple
infinite-dimensional $C^*$-algebra, no full embedding of
$C_0((0,1],M_2)$ and no pair of orthogonal full positive elements.
We give the three implications in Corollary~\ref{cor:embeddings}.

Carri\'on, Castillejos, Evington, Gabe, Schafhauser, Tikuisis and White
\cite[Questions~1.1 and~5.9]{CC} ask whether all traces on a factorial
tracially complete algebra are continuous for the uniform $2$-norm and
whether reduced products of factorial pairs of type $\II$ remain factorial.
Parts (3) and (4) answer both questions negatively. Part (3) also answers
\cite[Problem~XXII]{STW}. Evington \cite{Ev} proved the trace assertion for
uniform tracial completions of $\mathcal Z$-stable algebras. Vaccaro
\cite{Vac} obtained a failure of factoriality in type~I, as explained in
\cite[Remark~5.10]{CC}. Here a constant sequence of type $\II$ pairs suffices.

\subsection{The construction}
The representation of $(\mathbb Z/2)^{2k}$ on $M_{2^k}$ by tensor products
of Pauli conjugations contains every sign character once. The traceless
part omits just the trivial character. On a product of real projective
spaces this gives a bundle whose top Stiefel--Whitney class forces simultaneous
zeros (Lemma~\ref{lem:top}). For the tracial assertions we apply the calculation to both
off-diagonal blocks relative to a projection. Twisting by one additional line
removes the trivial character from these blocks as well.

We use projections of small relative rank to construct a discontinuous
trace. Projections of relative rank one half give two uniformly bounded
compressions on the ultrapower. In both cases the point of evaluation
depends on a finite list of sections. Allowing the list to run over all
finite subsets is essential because continuity of the limiting states is
precisely what is at issue.

\section{Two characteristic class calculations}\label{sec:class}

\subsection{The matrix bundles}
Fix $h\geq1$ and put $d_j=h2^j$ for $j\geq1$. Let
\[
 X_k(h)=\prod_{j=1}^{2k}\RP^{d_j},\qquad
 Y_k(h)=\prod_{j=1}^{2k}S^{d_j},\qquad
 X(h)=\prod_{j\geq1}\RP^{d_j}.
\]
The coordinatewise antipodal cover $Y_k(h)\to X_k(h)$ has group
$G_k=(\mathbb Z/2)^{2k}$. On $M_2$ use the two unitaries
\[
 U=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 V=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Since $UV=-VU$, their conjugations are commuting involutions. Let the
$(2i-1)$st and $2i$th generators of $G_k$ act on the $i$th tensor factor by
$\Ad U$ and $\Ad V$, respectively. Denote the associated matrix bundle by
$\B_k(h)$ and its traceless complex vector subbundle by $W_k(h)$. We use
the same symbols for pullbacks along coordinate projections.

Write $\lambda_j$ for the $j$th real tautological line. For
$v\in\F_2^{2k}$ put $L_v=(\bigotimes_{v_j=1}\lambda_j)\otimes_{\R}\C$.
The basis $1,U,V,UV$ consists of eigenvectors with the four distinct sign
characters. All but the identity are traceless. Tensoring these bases gives
orthogonal decompositions for the normalized Hilbert--Schmidt metric,
\begin{equation}\label{eq:decomposition}
 \B_k(h)=\bigoplus_{v\in\F_2^{2k}}L_v,\qquad
 W_k(h)=\bigoplus_{v\ne0}L_v.
\end{equation}

\begin{lem}\label{lem:top}
Let $L$ be the complexification of the tautological line on an additional
factor $\RP^{2h}$. The underlying real bundles of
\[
       W_k(h)^{\oplus h}\quad\text{and}\quad
       (L\otimes\B_k(h))^{\oplus h}
\]
have nonzero top Stiefel--Whitney class on $X_k(h)$ and
$\RP^{2h}\times X_k(h)$, respectively.
\end{lem}
\begin{proof}
Put $t_j=w_1(\lambda_j)$ and denote the degree-one generator on the
additional factor by $t_0$. By the projective space calculation and the
K\"unneth formula,
\[
 H^*(X_k(h);\F_2)=
 \F_2[t_1,\ldots,t_{2k}]/(t_j^{d_j+1}:1\leq j\leq 2k).
\]
For the enlarged base adjoin $t_0$ with $t_0^{2h+1}=0$.
The real bundle underlying a complexified real line is the sum of two
copies of that line. Hence the top classes, by \eqref{eq:decomposition}
and the Whitney product formula, are
\begin{align}
 \prod_{v\ne0}\left(\sum_jv_jt_j\right)^{2h}
     &=\prod_{j=1}^{2k}t_j^{h2^j},\label{eq:scalarclass}\\
 \prod_{v\in\F_2^{2k}}\left(t_0+\sum_jv_jt_j\right)^{2h}
     &=t_0^{2h}\prod_{j=1}^{2k}t_j^{h2^j}.\label{eq:blockclass}
\end{align}
To see the equalities, first work in the polynomial ring in lexicographic
order $t_{2k}>\cdots>t_1>t_0$. Exactly $2^{j-1}$ vectors have last nonzero
index $j$. The zero vector in the second product contributes $t_0^{2h}$.
Thus the right sides are the leading monomials with coefficient one.
In each case the total degree is the sum of the truncation exponents
$d_j$, including $2h$ for the extra factor when present. Every other
monomial exceeds at least one allowed exponent. The indicated monomials
survive.
\end{proof}

\subsection{Scalar values}
Fix $m\geq1$ for the rest of the paper. Set $X=X(m)$ and let $B$ be the
inductive limit of $\Gamma(X,\B_k(m))$ under the unital maps
$b\mapsto b\otimes 1_2$. Here $\Gamma$ denotes the algebra of continuous
sections with the supremum norm. These maps are well defined because each
new pair of group generators acts only on the new factor.

\begin{prop}\label{prop:scalar}
Any $m$ elements of $B$ are simultaneously scalar at a point of $X$.
\end{prop}
\begin{proof}
At a common finite stage, subtract the normalized trace from each section,
that is, replace $a_i$ by $a_i-\tr_{2^k}(a_i)1$. Fix the unused coordinates
of $X$ arbitrarily. The resulting tuple is a section of $W_k(m)^{\oplus m}$
on the remaining finite product. A nowhere-zero section would split off a
trivial real line, contrary to \eqref{eq:scalarclass}.

At each $x$ the matrix fibers have limit $D$. To pass to the limit note that
\[
                 x\longmapsto \max_i\dist(a_i(x),\C 1)
\]
is continuous at a finite stage and changes uniformly by at most the maximum
of the norm errors in the entries. For an arbitrary tuple in $B$ it is
therefore continuous with minimum zero on the compact space $X$.
\end{proof}

\subsection{Commutation at a point}
For positive integers $n,s,b$ let
\[
 h=2ns^2b,\qquad K=\RP^{2h}\times X(h),\qquad
 E=\C\oplus L^{\oplus b}.
\]
Here $\C$ denotes a trivial line. Over $K$ take the section algebra limit
$C(n,s,b)$ of the bundles
\begin{equation}\label{eq:rect}
            M_s\otimes\End(E)\otimes\B_k(h)
\end{equation}
under the same maps on the last tensor factor. Let $p$ be the projection
onto the trivial line in $E$, tensored with the other identities. Its
normalized trace is $1/(1+b)$.

\begin{prop}\label{prop:commute}
For any $n$ elements of $C(n,s,b)$ there is a point of $K$ at which their
values all commute with $p$.
\end{prop}
\begin{proof}
At a finite stage, the off-diagonal blocks of one section $a$ are
$pa(1-p)$ and $(1-p)ap$. The former takes values in $s^2b$ copies of
$L^*\otimes\B_k(h)$ and the latter in $s^2b$ copies of $L\otimes\B_k(h)$.
The sign line is self-dual. Collecting both blocks for all $n$ sections
therefore gives a section of $(L\otimes\B_k(h))^{\oplus h}$. After fixing the
unused coordinates, \eqref{eq:blockclass} forces a common zero. The two
blocks vanish exactly when $[a,p]=0$. For the limit take the minimum of
$\max_i\|[a_i(x),p(x)]\|$ as in Proposition~\ref{prop:scalar}.
\end{proof}

\section{A field over the Hilbert cube}\label{sec:field}

We realize the preceding algebras as restrictions of a single algebra of
continuous functions with values in $D$. It matters that the embeddings
respect the fibers and that one initial matrix block can be left unchanged.

\begin{lem}\label{lem:embed}
The algebra $B$ embeds unitally and fiberwise isometrically in $C(X,D)$.
If $s$ and $1+b$ are powers of two, $C(n,s,b)$ admits such an embedding
in $C(K,D)$ in which its first $M_s$ is the constant initial matrix block
of $D$.
\end{lem}
\begin{proof}
On $\RP^d$ the complexified tautological line becomes trivial after taking
a direct sum of $2^{d+1}$ copies. Indeed, let $\epsilon_i$ be exterior
multiplication by the $i$th basis vector on $\bigwedge^*\C^{d+1}$ and put
\[
  \gamma_i=\epsilon_i+\epsilon_i^*,\qquad
  C(y)=\sum_{i=1}^{d+1}y_i\gamma_i\quad(y\in S^d).
\]
The exterior algebra relations give $C(y)^*=C(y)$, $C(y)^2=1$ and
$C(-y)=-C(y)$. Thus $[y,\xi]\mapsto([y],C(y)\xi)$ gives the desired
unitary trivialization, since $(y,\xi)$ and $(-y,-\xi)$ represent the same
vector.

For one pair of projective factors write $H$ for the associated $M_2$
bundle, considered also as a Hilbert bundle with its Hilbert--Schmidt
metric. Take the tensor product of the two exterior spaces above, of
dimension $N$. Each of the four sign lines tensored with this space is
trivialized by using $C(y)$ in the factors selected by the character and
identity in the others. Their orthogonal sum trivializes $H\otimes\C^N$.
Left multiplication on $H$ hence realizes the matrix bundle as a unital
$*$-subbundle of the constant $M_{4N}$ bundle.

Tensoring over successive pairs gives compatible embeddings, since left
multiplication by the identity acts identically. The infinite target tensor
product is $D$ by grouping factors of size two. The same argument
trivializes $E\otimes\C^{N_0}$ for some power of two $N_0$, and realizes
$\End(E)$ on this trivial bundle. In \eqref{eq:rect} keep $M_s$ as the
first factor and use these representations for the remaining factors.
The new sizes are again powers of two. All representations are isometric
on the fibers, also after passing to the limit.
\end{proof}

At any point, every prescribed finite-stage matrix value extends to a
section using a local trivialization and a cutoff. The evaluation image
of the limit algebra is closed and contains the dense union of these
matrix algebras. Thus each evaluation image in Lemma~\ref{lem:embed} is
isomorphic to $D$. The algebras are separable and nuclear, being sequential
limits of homogeneous algebras over compact metrizable spaces.

\subsection{Putting the two ranks in one field}
For $n\geq1$ set
\[
 s_n=2^n,\qquad
 b_n=\begin{cases}2^n-1& n\ \text{odd},\\1&n\ \text{even},\end{cases}
 \qquad
 \rho_n=\frac1{1+b_n}=
 \begin{cases}2^{-n}& n\ \text{odd},\\1/2&n\ \text{even}.\end{cases}
\]
Let $K_n,C_n,p_n$ denote the base, algebra and projection of
\eqref{eq:rect} with parameters $(n,s_n,b_n)$. Use the embeddings of
Lemma~\ref{lem:embed} and set
\[
 K_*=\left(\coprod_{n\geq1}K_n\right)^+,\qquad
 B_*=\{f\in C(K_*,D): f|_{K_n}\in C_n\ \text{for all }n\}.
\]
Here $+$ denotes one-point compactification, with added point $\infty$.
Each $K_n$ is clopen in $K_*$. Restriction onto $C_n$ is surjective by
extension by zero. Evaluation at infinity gives an exact sequence
\begin{equation}\label{eq:infty}
 0\longrightarrow\bigoplus_{n\geq1}^{c_0} C_n
   \longrightarrow B_*\xrightarrow{\ \mathrm{ev}_\infty\ }D
   \longrightarrow0.
\end{equation}
For surjectivity choose approximants to a given $d\in D$ from the first
$n$ tensor factors, converging to $d$ in norm. Use the $n$th approximant
as a constant section on $K_n$. These sections belong to $C_n$ precisely
because we retained the initial matrix blocks. The kernel description
follows from norm continuity at infinity.

The compact metrizable space $Z=X\sqcup K_*$ admits a closed embedding
into $Q$, for example by taking suitably scaled distances to a countable
dense set. Identify $Z$ with its image and define
\begin{equation}\label{eq:A}
          A=\{f\in C(Q,D): f|_Z\in B\oplus B_*\}.
\end{equation}

\begin{prop}\label{prop:fibers}
The algebra $A$ is a separable unital nuclear continuous $C(Q)$-algebra.
All fibers are isomorphic to $D$. Its primitive ideal space is $Q$ and
it is nowhere scattered.
\end{prop}
\begin{proof}
The restriction $C(Q,D)\to C(Z,D)$ is onto. Its range is closed and
contains all finite sums of continuous scalar functions on $Z$ times
constant matrices from $D$, by scalar extension. Such sums are dense by
a partition of unity. We therefore have an exact sequence
\[
 0\longrightarrow C_0(Q\setminus Z,D)\longrightarrow A
       \longrightarrow B\oplus B_*\longrightarrow0.
\]
Nuclearity follows from \eqref{eq:infty} and permanence under extensions.
The algebra is separable and contains $C(Q)1$ centrally. Evaluation on $Z$
gives exactly the specified images and evaluation off $Z$ is onto $D$ by
cutoffs. For each $x$, its kernel is
$\overline{C_0(Q\setminus\{x\})A}$, since a function vanishing at $x$ can
be cut off near $x$ with arbitrarily small norm error. The norms of the
fiber values are continuous by \eqref{eq:A}.

An irreducible representation restricts to a character on $C(Q)1$ and hence
factors through the corresponding evaluation. Since the fibers are simple,
the evaluation kernels are precisely the primitive ideals. The sets on
which a section has nonzero norm are open, and scalar functions supply a
basis of such sets. This gives the asserted homeomorphism.

Every nonzero irreducible representation thus has image isomorphic to
$D$. Its intersection with the compact operators is an ideal and must be
zero, since a compact identity would force a finite-dimensional
representation. If some quotient contained a nonzero elementary ideal,
the defining irreducible representation of that ideal would extend to
the quotient and yield an irreducible representation of $A$ whose image
contains nonzero compact operators. This proves nowhere scatteredness.
\end{proof}

\section{Fullness and the three embedding questions}\label{sec:full}

\begin{prop}\label{prop:full}
Every $m$ elements of $A$ are scalar at a common point of $X$. In particular,
no $m$ quasinilpotents generate $A$ as a closed ideal, and the only
projections of $A$ are $0$ and $1$.
\end{prop}
\begin{proof}
Restrict the tuple to $X$ and use Proposition~\ref{prop:scalar}. A scalar
value of a quasinilpotent must vanish by spectral inclusion. The ideal
generated by a tuple of quasinilpotents is therefore contained in the
kernel of the common evaluation. A projection scalar at a point equals
zero or one there. For a norm-continuous projection both loci are clopen,
since a nonzero projection has norm one. Connectedness of $Q$ gives the
claim.
\end{proof}

\begin{cor}\label{cor:embeddings}
The algebra $A$ has no nonzero finite-dimensional representations.
The following three assertions hold.
\begin{enumerate}
 \item There are no two orthogonal full positive elements of $A$.
 \item No $*$-homomorphism from $C_0((0,1],M_2)$ to $A$ has full image.
 \item No unital simple infinite-dimensional $C^*$-algebra embeds in $A$.
\end{enumerate}
Moreover $A$ fails the Global Glimm Property.
\end{cor}
\begin{proof}
The representation assertion follows from Proposition~\ref{prop:fibers}.
If $a,b$ are orthogonal positive elements, then $a=(a-b)_+$ and
$b=(a-b)_-$. At a scalar value of $a-b$ one of these parts vanishes.
This precludes fullness of that part.

Each of $t\mapsto te_{11}$ and $t\mapsto te_{22}$ generates the cone as
an ideal. Indeed the scalar function $t$ is strictly positive on $(0,1]$
and each matrix unit on the diagonal is full in $M_2$. A homomorphism
with full image would thus give two orthogonal full positive elements.

An embedding of a unital simple infinite-dimensional algebra would be
unital by Proposition~\ref{prop:full}. Continuous functions with disjoint
supports meeting the spectrum of a nonscalar selfadjoint element give
two nonzero orthogonal positive elements there. Simplicity makes each
full, and unitality makes their images full in $A$.

Finally the Global Glimm Property at $a=1$ and $\eps=1/2$ requires a
cone map whose image generates an ideal containing $(1-\eps)1$.
Equivalently for this test one needs a full square-zero element
\cite[Theorem~3.6]{GG}. Such an element is quasinilpotent and is excluded
by Proposition~\ref{prop:full}.
\end{proof}

\begin{rem}\label{rem:sharp}
The number $m$ is sharp for simultaneous scalar values, even in the
combined field. On the first sphere $S^{2m}$ group the first $2m$ real
coordinates in pairs as $m$ complex coordinates, and keep the last real
coordinate. Multiply each by $V$ in the first tensor factor. These $m+1$
sections descend to $X$ since conjugation by $U$ changes the sign of $V$
and conjugation by $V$ fixes it. They are traceless and never all zero.
On $K_*$ take the first section to be a fixed nonscalar in the initial
$M_2$ and set the rest to zero. These data on $Z$ lie in one fixed finite
initial block $M_{2^l}$ of $D$. Extend them to $Q$ in that block. With a
compatible metric on $Q$, add $\dist(x,Z)1_{2^l}\otimes V$ in the next
tensor factor to the first section. The partial trace over $M_{2^l}$
shows that it is nonscalar off $Z$. The extensions belong to $A$ by
\eqref{eq:A}.
\end{rem}

\section{Uniform tracial completion}\label{sec:traces}

Write $\tau_x$ for evaluation at $x\in Q$ followed by the unique trace of
the fiber $A_x$. For $a\in A$ the function $x\mapsto\tau_x(a)$ is
continuous, since the trace on each embedded copy of $D$ is the restriction
of the trace of the ambient $D$.

\begin{prop}\label{prop:bauer}
Integration of the traces $\tau_x$ identifies $\Prob(Q)$ affinely and
homeomorphically with $T(A)$. In particular $T(A)$ is a Bauer simplex and
\[
             \|a\|_{2,u}=\sup_{x\in Q}\tau_x(a^*a)^{1/2}.
\]
\end{prop}
\begin{proof}
The GNS von Neumann algebra of an extreme trace is a factor, so $C(Q)1$
acts there by evaluation at some $x$. The description of the evaluation
kernel in Proposition~\ref{prop:fibers} shows that the representation
factors through $A_x$. Uniqueness of the tracial state there gives
$\tau_x$. The integration map is continuous and affine and has compact
image containing every extreme trace. It is onto by the Krein--Milman
theorem. Restriction to $C(Q)1$ recovers the measure, giving injectivity.
The last equality follows by integration and use of point masses.
\end{proof}

\subsection{Realizing the completion}
Let $R_x$ denote the tracial von Neumann closure of $A_x$, with trace
still denoted by $\tau_x$. Each $R_x$ is isomorphic to $R$, since $A_x$
is the CAR algebra. In the bounded product $\prod_x R_x$ take the
$\|\cdot\|_{2,u}$-closure of each norm ball of $A$ and let $\M$ be the
union. We use the same supremum formula for the uniform norm on these
balls.

\begin{lem}\label{lem:complete}
The resulting $\M$ is a $C^*$-algebra, its operator norm unit ball is the
uniform $2$-norm closure of the unit ball of $A$, and its evaluation at
each $x$ maps that ball onto the unit ball of $R_x$.
\end{lem}
\begin{proof}
The norm balls of the product are complete for the uniform $2$-norm by
coordinatewise completeness and the uniform Cauchy criterion.
Multiplication and adjoints extend on bounded sets, using
$\|ab\|_{2,u}\leq\|a\|\|b\|_{2,u}$ and the tracial inequality with the
roles of the norms reversed.

For the unit ball, replace an approximant $z$ by its truncation
$c=u\min\{|z|,1\}$, written in the polar decomposition $z=u|z|$.
The expression $c=z f(|z|)$ with $f(t)=1/\max\{1,t\}$ belongs to $A$
when $z$ does. In each $R_x$ and for each contraction $w$ we have
\[
 \operatorname{Re}\tau_x((z-c)^*(w-c))
   =\operatorname{Re}\tau_x\big((|z|-1)_+(u^*w-1)\big)\leq0.
\]
Here all entries are evaluated at $x$ and the last inequality uses
$\operatorname{Re}(u^*w)\leq 1$. Expanding the square gives
$\|c-w\|_{2,x}\leq\|z-w\|_{2,x}$, where $\|\cdot\|_{2,x}$ is the
$2$-norm induced by $\tau_x$. This proves the assertion about the unit ball.
Rescaling gives the analogous statement on every ball. A norm-convergent
sequence is bounded and uniformly $2$-convergent, so $\M$ is norm closed.

Fix a contraction $v\in R_x$. By Kaplansky density choose contractions
$v_j\in A_x$ with $\|v_j-v\|_{2,x}<2^{-j-2}$. Lift them to contractions
$a_j\in A$ using truncation. Starting with $c_1=a_1$, suppose $c_j(x)=v_j$.
Continuity gives a neighborhood of $x$ on which
$\|a_{j+1}-c_j\|_{2,y}<2^{-j}$. Choose a scalar cutoff $g$ supported
there, with $0\leq g\leq1$ and $g(x)=1$. Then
\[
             c_{j+1}=(1-g)c_j+g a_{j+1}
\]
is a contraction lifting $v_{j+1}$ and within $2^{-j}$ of $c_j$ in the
uniform $2$-norm. Its sequence converges to the required lift of $v$.
\end{proof}

\begin{prop}\label{prop:factor}
The pair $(\M,\T)$ is strictly separable, factorial and of type $\II$.
The map
\[
               E_Q(z)(x)=\tau_x(z(x))
\]
makes $\M$ a continuous $W^*$-bundle over $Q$ with fibers $R_x$.
\end{prop}
\begin{proof}
The functions $E_Q(z)$ and $x\mapsto\|z(x)\|_{2,x}$ are continuous by
uniform approximation. The map $E_Q$ is a faithful tracial conditional
expectation onto the central $C(Q)$. Lemma~\ref{lem:complete} gives
completeness of the unit ball and identifies the fibers. The same ball
is separable in uniform $2$-norm because $A$ is norm separable. These
are the claimed bundle structure and strict separability.

The designated set is
\[
          \T=\{\tau_\mu=\mu\circ E_Q:\mu\in\Prob(Q)\}.
\]
It is weak$^*$ compact. If $\sigma$ is a tracial state dominated by
$C\tau_\mu$ for some $C>0$, then
\[
           |\sigma(z)|^2\leq \sigma(z^*z)\leq C\|z\|_{2,u}^2.
\]
Thus $\sigma$ is determined by its restriction to $A$ and is designated
by Proposition~\ref{prop:bauer}. Both summands of a proper convex
decomposition of $\tau_\mu$ satisfy such a bound. This proves factoriality.

To check type $\II$ for every $\mu$, first form the GNS representation of
$A$ for $\tau_\mu|_A$. On the measurable field $L^2(A_x,\tau_x)$ a
countable norm-dense subset of $A$ gives a fundamental family of sections,
since evaluations are onto and the inner products are continuous. The
map $a\mapsto(x\mapsto a(x))$ is isometric for the GNS norm and has dense
range in the direct integral. Indeed the range contains products of those
sections by continuous scalar functions, which are dense by approximation
of measurable scalar functions in $L^2(\mu)$. The von Neumann algebra
generated by $C(Q)$ is the diagonal $L^\infty(Q,\mu)$. The direct integral
decomposition theorem for von Neumann algebras therefore gives
\[
              \pi_{\tau_\mu|_A}(A)''\cong
                     \int_Q^\oplus R_x\,d\mu(x).
\]
In this application the generating family is countable and generates the
indicated von Neumann algebra at every point. Completing $A$ on bounded
balls leaves this GNS closure unchanged. Indeed bounded $2$-norm
approximation gives strong convergence on the dense set of bounded GNS
vectors by the tracial inequalities. The displayed integral is finite with
no type I summand. This is the type $\II$ condition of
\cite[Definition~3.8]{CC}.
\end{proof}

\subsection{The two tests after completion}
A priori elements of the completion need only vary continuously in uniform
$2$-norm. Both characteristic class tests survive in this topology.

\begin{lem}\label{lem:tests}
For every $m$ elements of $\M$ there is a point of $X$ where they are all
scalar. For every $n$ elements of $\M$ there is a point of $K_n$ where
they all commute with $p_n$.
\end{lem}
\begin{proof}
For the two assertions take respectively the minima of
\[
 x\longmapsto\max_{i\leq m}\|z_i(x)-\tau_x(z_i)1\|_{2,x},
 \qquad
 y\longmapsto\max_{i\leq n}\|[z_i(y),p_n(y)]\|_{2,y}
\]
on $X$ and $K_n$. For tuples in $A$ the functions are continuous with
minimum zero by Propositions~\ref{prop:scalar} and~\ref{prop:commute}.
Both change uniformly by at most twice the largest uniform $2$-norm error
of the entries. Their limits are continuous with minimum zero on the same
compact sets. The fiber traces are faithful.
\end{proof}

\begin{cor}\label{cor:bundle}
The bundle has no projection of constant trace $1/2$ and is neither trivial
nor locally trivial. No finite set of sections generates every fiber as a
von Neumann algebra.
\end{cor}
\begin{proof}
A projection has a scalar value by the first test and consequently has
trace zero or one there. A trivial bundle has a constant projection of
trace $1/2$. Local triviality would imply triviality by the theorem of
Evington and Pennig \cite{EP}, since the base is compact Hausdorff and all
fibers are $R$. Given a finite set, take an even $n$ at least its size.
By the second test, at some point the commutant of the set inside $R_y$
contains a projection of trace $1/2$. The commutant of $R_y$ in itself
consists only of scalars.
\end{proof}

For related constructions of non-locally trivial bundles with fixed
factorial fibers and of bundles without a finite family of fiberwise
generators, see Mommaerts \cite{Mom} and Hayes \cite{Hay}. Here both
conclusions hold with the hyperfinite factor over the Hilbert cube.

\section{A discontinuous trace on the completion}\label{sec:discontinuous}

The projections $p_n$ live over closed subsets of the cube. We first
extend them while keeping the trace small. We need positive contractions
globally and projections only on the prescribed subsets.

\begin{lem}\label{lem:extensions}
There are positive contractions $e_n\in A$ with pairwise disjoint supports
such that
\[
    e_n|_{K_n}=p_n,\qquad e_n|_{Z\setminus K_n}=0,\qquad
                      0\leq E_Q(e_n)\leq\rho_n 1 .
\]
\end{lem}
\begin{proof}
Use the fixed embedding of the field into $C(Q,D)$ and let $\tau_D$ be
the trace of $D$. The prescribed map on $Z$ is continuous since $K_n$ is
clopen in $Z$. Its values belong to the closed convex subset
\[
              \{d\in D:0\leq d\leq1,\ \tau_D(d)\leq\rho_n\}.
\]
Cover $Q\setminus Z$ by balls of radii less than a third of the distances
of their centers to $Z$. Take a locally finite partition of unity
subordinate to that cover. Associate to each ball the prescribed value
at a nearest point of $Z$ to its center. The corresponding convex
combinations extend the map continuously. Indeed, as a point approaches
$z\in Z$, all nearest points contributing to its combination approach
$z$ uniformly by the radius bound.

For each $n$ choose a cutoff equal to one on $K_n$ and supported in its
open neighborhood of radius $\dist(K_n,Z\setminus K_n)/3$. These radii
are positive, and for any two components their sum is at most two thirds
of the distance between the components. Multiplying by the cutoffs gives
disjoint supports and preserves the trace bounds. Membership in $A$
follows from \eqref{eq:A}.
\end{proof}

For $y\in K_n$ write
\begin{equation}\label{eq:state}
          \varphi_{n,y}(z)=\rho_n^{-1}\tau_y(p_n(y)z(y)),
           \qquad z\in\M.
\end{equation}
This is a state by cyclicity and the trace of $p_n(y)$. If $z(y)$ commutes
with $p_n(y)$, then
\begin{equation}\label{eq:comm}
               \varphi_{n,y}([z,w])=0\qquad(w\in\M).
\end{equation}
We use this identity twice, with two different choices of $\rho_n$.

\begin{prop}\label{prop:extra}
There is a tracial state $\alpha$ on $\M$ different from the designated
extension of its restriction to $A$. It is discontinuous in uniform
$2$-norm on the unit ball.
\end{prop}
\begin{proof}
For $N\geq1$ form the sum in uniform $2$-norm
\[
                   H_N=\sum_{\substack{n\geq N\\n\ {\rm odd}}}e_n.
\]
Every finite partial sum is a positive contraction by disjointness of
supports. At any point at most one term is nonzero, and
$\tau_x(e_n^2)\leq\tau_x(e_n)\leq2^{-n}$ for odd $n$. Thus the tails
are uniformly Cauchy and $\|H_N\|_{2,u}\leq2^{-N/2}$. Completeness gives
$H_N\in\M$, positive by fiberwise convergence on bounded balls.

Direct pairs $(F,l)$, consisting of a finite subset of $\M$ and a positive
integer, by inclusion and the usual order. For each pair take an odd
$n\geq\max\{|F|,l\}$ and use Lemma~\ref{lem:tests} to find $y\in K_n$
where all elements of $F$ commute with $p_n(y)$ after evaluation. Choose
a weak$^*$ convergent subnet of the states \eqref{eq:state} and call its
limit $\alpha$. For each $z,w\in\M$, eventually $z\in F$, so
\eqref{eq:comm} gives $\alpha([z,w])=0$.

For fixed $N$ we eventually have $n\geq N$ and $H_N(y)=p_n(y)$.
Consequently $\alpha(H_N)=1$. Every member of $\T$ is bounded by
$\|\cdot\|_{2,u}$ in absolute value and hence tends to zero on the
sequence $(H_N)$. The two extensions of $\alpha|_A$ are distinct.
\end{proof}

In fact $\alpha|_A=\tau_\infty$. For $a\in A$ choose initial-block
matrices $d_n\in M_{2^n}$ converging to $a(\infty)$ in the ambient $D$.
Continuity at infinity gives $\sup_{y\in K_n}\|a(y)-d_n\|\to0$.
Compression to $p_n(y)$ leaves the normalized first-block trace unchanged
on $d_n$, so \eqref{eq:state} converges to $\tau_\infty(a)$ uniformly in
the point chosen. This identifies the extreme trace whose extension
fails to be unique.

\section{Failure of factoriality in every free ultrapower}

Fix a free ultrafilter $\omega$ on $\N$. With the convention of
\cite[Definition~5.2]{CC}, put
\[
 \M^\omega=\ell^\infty(\N,\M)/
  \{(z_j):\lim_{j\to\omega}\|z_j\|_{2,u}=0\}.
\]
For $\sigma_j\in\T$ the formula
$[(z_j)]\mapsto\lim_{j\to\omega}\sigma_j(z_j)$ defines a limit trace.
Their weak$^*$-closed convex hull is $\T^\omega$. The resulting pair is
tracially complete by \cite[Proposition~5.4]{CC}.

\begin{prop}\label{prop:split}
There are two tracial states on $\M^\omega$, both outside $\T^\omega$,
whose arithmetic mean belongs to $\T^\omega$.
\end{prop}
\begin{proof}
Use the even components, on which $\rho_{2j}=1/2$. In $\M^\omega$ let
\[
                P=[(e_{2j})],\qquad
                U=[(2E_Q(e_{2j})1)] .
\]
They are positive contractions by Lemma~\ref{lem:extensions}, and $U$ is
central. Integration gives
$\sigma(e_{2j})=\sigma(2E_Q(e_{2j})1)/2$ for every $\sigma\in\T$.
Consequently
\begin{equation}\label{eq:hyperplane}
                  2\sigma(P)=\sigma(U)\qquad(\sigma\in\T^\omega),
\end{equation}
first for limit traces and then by convexity and weak$^*$ continuity.

For a finite subset $F\subset\M^\omega$ choose bounded representatives
of its members. For $2j\geq |F|$ take $y_j\in K_{2j}$ where their
$j$th entries commute with $q_j=p_{2j}(y_j)$ after evaluation.
Lemma~\ref{lem:tests} permits this choice independently at each index.
At the finitely many remaining indices choose $y_j\in K_{2j}$ arbitrarily
and again set $q_j=p_{2j}(y_j)$.

For $z=[(z_j)]$ define
\begin{align*}
  \alpha_F(z)&=\lim_{j\to\omega}2\tau_{y_j}(q_jz_j(y_j)),\\
  \beta_F(z)&=\lim_{j\to\omega}2\tau_{y_j}((1-q_j)z_j(y_j)).
\end{align*}
Both formulas give states on the quotient. Indeed, for either
$r_j=q_j$ or $r_j=1-q_j$, Cauchy--Schwarz gives
\[
    |2\tau_{y_j}(r_jz_j(y_j))|\leq
         2\tau_{y_j}(r_j)^{1/2}\|z_j\|_{2,u}
         =\sqrt2\|z_j\|_{2,u}.
\]
Their average is the limit trace from the point traces $\tau_{y_j}$.
Both vanish on $[z,w]$ for $z\in F$ and arbitrary $w\in\M^\omega$ by
\eqref{eq:comm} and its complementary version, since the ultrafilter is
free. At the selected points $e_{2j}(y_j)=q_j$ and
$2E_Q(e_{2j})(y_j)=1$. Hence
\[
      \alpha_F(P)=1,\qquad \beta_F(P)=0,\qquad
                      \alpha_F(U)=\beta_F(U)=1.
\]
Direct the finite subsets by inclusion and take a joint weak$^*$ convergent
subnet of $(\alpha_F,\beta_F)$ in the product of the two state spaces.
The limits $\alpha_\omega,\beta_\omega$ are tracial because every fixed
element eventually belongs to $F$. Their mean belongs to the closed set
$\T^\omega$. The displayed evaluations persist in the limit, and each
state violates \eqref{eq:hyperplane}. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the algebra in \eqref{eq:A}. Propositions~\ref{prop:fibers}
and~\ref{prop:full} give (1). Propositions~\ref{prop:bauer}
and~\ref{prop:factor} give (2). Proposition~\ref{prop:extra} gives (3),
and Proposition~\ref{prop:split} gives (4). The choice of $A$ preceded
the choice of $\omega$.
\end{proof}

\end{document}